\documentclass{birkau}

\usepackage{amsmath,amssymb,url,multicol}
\usepackage{tikz,tikz-cd}
\definecolor{ink}{named}{black}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\B}{\mathbf{B}}

\begin{document}


\title[Dualizable Finite Basis Problem]{A Counterexample to Dualizable Finite Basis Problem}



\corrauthor[C.-Y. Lin]{Chun-Yu Lin}
\address{Department of Logic, Faculty of Arts, Charles University \\ Prague 116 38, Czech Republic}
\email{chunyumaxlin@gmail.com}



\subjclass{08A62, 03C05, 08C20}

\keywords{Finite basis problem; Dualizable algebras}

\begin{abstract}
In this paper, we construct a dualizable 42-element algebra with no finite identity basis. This disprove McNalty's conjecture that every dualizable finite algebra of finite signature finitely based.
\end{abstract}
\maketitle

\newcommand{\sect}[2]{\par\medskip\noindent{\color{ink}\large\sffamily\bfseries
  \textcolor{teal}{#1}\quad #2}\par\nobreak\smallskip}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1.}\enspace}

\newcommand{\C}{\mathbf C}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\F}{\mathbb F}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\gHom}{\Hom_{\mathrm{Grp}}}
\newcommand{\alg}[1]{\mathbf{#1}}
\setlength{\parindent}{1.2em}
\setlength{\parskip}{2pt}
\setlength{\emergencystretch}{1.4em}
\raggedbottom

\medskip

\section{Methodology and AI Use}
The author first read the paper written by Shaheen and Willard \cite{SW} and asked ChatGPT Astra 6.3 (Max) to use the counterexample in this paper to construct a counterexample of McNulty's dualizable finite basis problem. The content of this paper is reorganized by the author according to the content generated by AI. A completely human written proof will be updated later.
\section{Introduction}
Let $A$ be a finite algebra and let $\mathbb{A}$ be alter-ego \footnote{An alter-ego of A is a topological structure obtained by equipping the set $A$ with a system of finitary operations, relations, and partial operations, each one being a subalgebra of an appropriate direct power of $A$,
and endowing A with the discrete topology.} of $A$ \cite{DD}. We say that $\mathbb{A}$ dualizes A provided, for all algebras $B$ of the same signature as $A$, the evaluation maps are the only
continuous structure preserving maps from $hom(B, A)$ to $\mathbb{A}$. The algebra $A$
is dualizable if there exists some compatible discrete topological structure $\mathbb{A}$ on A that dualizes $A$. An algebra $A$ is called \emph{finitely based} if the equational theory of $A$ is finitely axiomatizable.  McNulty's dualizable finite basis problem \cite{M} asks whether every finite dualizable algebra of finite signature has a finite equational basis. The construction below gives a negative answer. It adds a second copy of the
identity to the set of elements acting in a regular group action. This leaves the identities unchanged and provides enough homomorphisms to recover a coordinate by two-valued tests.

\section{The algebra and its identities}
\noindent
Let $G=S_3$ with identity $1$. Set $L=G\sqcup\{1'\}$ and let
$\lambda:L\to G$ fix $G$ pointwise and send $1'$ to $1$.
Define $\mathbf{A}=(L\times G; f,d)$ by
\[
 f(x,s)=(x,\lambda(x)s),\qquad d\big((x,s),(y,t)\big)=(x,t).
 \tag{1}
\]
Call $x$ the letter and $s$ the state. Only $f$ and $d$ are basic operations.

\begin{theorem}
 The algebra $\mathbf{A}$ has no finite basis of identities. The discrete
structure consisting of all subalgebras of $\mathbf{A}^r$ as relations, for
$1\le r\le 3$, dualizes $\mathbf{A}$. In particular both signatures are finite.   
\end{theorem}
More explicitly, write $\mathbb A$ for this relational structure. For every
algebra $\B$ of the same signature, give $\Hom(\mathbf{B},\mathbf{A})$ its induced
structure and topology in $\mathbb A^B$. We will show that every continuous
relation-preserving map $\Hom(\mathbf{B},\mathbf{A})\to\mathbb A$ has the form
$h\mapsto h(b)$ for some $b\in B$. No finiteness or separation hypothesis
on $\mathbf{B}$ is needed.

\subsection{Equational theory}
Let $\C$ be the subalgebra on $G\times G$. We invoke the following result.
\begin{theorem}[\cite{SW}]
Suppose that a finite non-nilpotent group $G$ acts faithfully on a finite set $S$. Then the algebra $\mathbf{C}=(G\times S,f,d)$ with operations $f: G\times S \to G\times S,(g,s)\mapsto(g,gs)$ and $d: (G \times S)\times (G \times S)\to G \times S, ((g,s),(h,t))\mapsto (g,t)$ is inherently nonfinitely based.
\end{theorem}
On inputs $(x_i,s_i)$ every
term has the form
\[
 \big(x_j,\ w(\lambda(x_1),\ldots,\lambda(x_m))s_\ell\big),
 \tag{2}
\]
where $w$ is a word, possibly empty. This follows by induction. Applying $f$ prefixes one letter to $w$, and $d$ takes the first coordinate of one term and the second coordinate of the other. An identity of $\C$ must have the same $j$ on both sides, since the letters are independent. Setting all letters to $1$ shows that the state
indices $\ell$ also agree. Setting all states to $1$ gives equality of the two words throughout $G$. These three conditions suffice in $\mathbf{A}$ by (2).
Consequently $\Id(\mathbf{A})=\Id(\C)$.

The regular action of $S_3$ is faithful, and $S_3$ is nonnilpotent since
its Sylow $2$-subgroups are not normal. Thus the group-action result of
Lawrence and Willard \cite{LW}, in the precise signature of
Shaheen and Willard \cite[Theorem 1.1]{SW}, says that $\C$ is inherently
nonfinitely based. This proves the first assertion. Section 4 gives a
direct proof with a finite witness for every variable bound.

\subsection{The group fact used below}
For any subgroup $K\le G^J$, give $\gHom(K,G)$ the subspace topology
from the discrete power $G^K$. If a continuous map from this space to
$G$ agrees on every set of at most three points with some evaluation at
an element of $K$, it is one evaluation on the whole space. Indeed, the
alter ego for the dihedral group of order six in \cite[\S2, Theorem 2]{DQ}
has a constant, an automorphism and two partial binary operations. Each
operation is preserved by interpolating at its arguments and its value. This makes the map a
morphism of the dual structures, so the duality theorem applies.
Section 3 proves the group fact directly.

\section{Duality for arbitrary algebras}
\noindent
Let $\mathbf{B}$ have signature $(f,d)$, put $H=\Hom(\mathbf{B},\mathbf{A})\subseteq A^B$,
and let $\mathbf{A}lpha:H\to A$ be continuous and preserve the stated relations.
For $1\le r\le 3$ and $h_1,\ldots,h_r\in H$ the relation
\[
 R=\{(h_1(b),\ldots,h_r(b)):b\in B\}
\]
is a subalgebra of $\mathbf{A}^r$ whenever $B$ is nonempty. The tuple
$(h_1,\ldots,h_r)$ belongs pointwise to $R$. Hence there is a common $b$
such that
\[
 \alpha(h_j)=h_j(b)\qquad(1\le j\le r). \tag{3}
\]
If empty algebras are admitted, $H$ for empty $B$ is a singleton that
satisfies every unary relation pointwise. Two disjoint singleton
subalgebras, for example $\{(1,1)\}$ and $\{(1',1)\}$, rule out any
morphism, as required. Hereafter $B$ is nonempty.

\subsection{Decomposing the evaluation image}
Write $(u_b,v_b)=(h(b))_{h\in H}\in L^H\times G^H$, and set
$U=\{u_b:b\in B\}$ and $V=\{v_b:b\in B\}$. By $d$, the image is all
of $U\times V$. Write $\bar u=\lambda\circ u$ and put
$K=\langle\bar u:u\in U\rangle\le G^H$.
By $f$, each $\bar u$ maps $V$ into $V$ by left multiplication.
Its inverse is its fifth power. Thus $K$ acts on $V$, freely by cancellation
in $G^H$. Choose one representative $t_i$ from each orbit, indexed by $i\in I$.
Writing $v_b=k_bt_{i_b}$ gives a surjection
\[
 B\longrightarrow U\times K\times I,\qquad b\longmapsto(u_b,k_b,i_b).
\]
In these coordinates $f$ sends $(u,k,i)$ to $(u,\bar u k,i)$, and
$d$ takes $u$ from its first input and $(k,i)$ from its second.

\subsection{Selecting a letter and an orbit}
Fix $\tau\in G\setminus\{1\}$. For arbitrary $p:U\to\{1,1'\}$ and
$q:I\to\{1,\tau\}$ the map $m_{p,q}(b)=(p(u_b),q(i_b))$ lies in $H$,
since both possible letters act trivially. By (3) for one and two points,
$\alpha(m_{p,q})=(P(p),Q(q))$ for continuous maps $P,Q$ into the
respective two-element sets. Indeed equal $p$'s force equal first outputs,
and equal $q$'s force equal second outputs. Continuity follows by fixing
one parameter and varying the other.

Each of $P,Q$ agrees on any three inputs with a common projection by (3).
Such a continuous map $2^D\to2$ is a projection. Identifying inputs with
subsets of $D$, it preserves constants, complements and intersections
by testing one, two and three inputs, respectively. Continuity at $D$
gives a finite set with value one. Some singleton has value one by finite
union preservation, which forces evaluation at its unique member.
Thus $P(p)=p(u_0)$ and $Q(q)=q(i_0)$ for fixed $u_0,i_0$.
Choose $m_*=m_{p,q}$ with $p$ taking $1'$ only at $u_0$ and $q$ taking
$\tau$ only at $i_0$. Every witness to (3) involving $m_*$ has
$u_b=u_0$ and $i_b=i_0$.

\subsection{Recovering the group element}
For $\rho\in\gHom(K,G)$ define $h_\rho(b)=(\rho(\bar u_b),\rho(k_b))$.
The coordinate formulas show $h_\rho\in H$. The map
$F(\rho)=\pi_2\alpha(h_\rho)$ is continuous, since each $h_\rho(b)$
uses only two evaluations of $\rho$. Given up to three $\rho_j$, apply
(3) to the $h_{\rho_j}$ to obtain $F(\rho_j)=\rho_j(k_b)$ with the same
$k_b$ for every $j$. By the group fact on page 1, $F(\rho)=\rho(k_0)$
for one fixed $k_0\in K$.

For $h\in H$ take $\rho_h(k)=k(h)$. Apply (3) to $m_*,h,h_{\rho_h}$.
Its witness satisfies $k_b(h)=F(\rho_h)=k_0(h)$. Therefore
$\alpha(h)=(u_0(h),k_0(h)t_{i_0}(h))$.
Surjectivity supplies one $b_0$ with coordinates $(u_0,k_0,i_0)$, so
$\alpha(h)=h(b_0)$ for all $h$. Conversely evaluations are continuous and
preserve pointwise relations. If $\B$ embeds in a power of $\mathbf{A}$, its
homomorphisms to $\mathbf{A}$ separate points, so $b_0$ is then unique.
\hfill$\square$

\section{A direct proof of the group fact}
\noindent
Here is the interpolation argument for $G=S_3$, without invoking a
duality theorem. Take $K\le G^J$ and put $X=\gHom(K,G)$ with its
pointwise topology. Let $F:X\to G$ be continuous. Assume that for each
list of at most three $\rho_i\in X$ there is some $k\in K$ with
$F(\rho_i)=\rho_i(k)$ simultaneously. We seek one $k$ for all of $X$.

Identify $G$ with $\F_3\rtimes\F_2$, with multiplication
\[
  (a,s)(b,t)=(a+(-1)^s b,s+t).
\]
Write $\epsilon:G\to\F_2$ for the second projection and
$P=K\cap(\ker\epsilon)^J$. Thus $P$ is a normal elementary abelian
$3$-subgroup, written additively when convenient, and $k^4\in P$ for
every $k\in K$. All homomorphism spaces below are compact Hausdorff,
being defined by closed equations in products of finite discrete spaces.

\subsection{Continuous linear functionals}
For a linear subspace $W\le\F_p^D$, any continuous linear functional
$W\to\F_p$ is a finite linear combination of coordinate evaluations.
Indeed its kernel contains all vectors vanishing on some finite set
$D_0\subseteq D$ by continuity at zero. The functional therefore factors
through the image in $\F_p^{D_0}$ and extends linearly to that finite space.

\subsection{Removing the sign}
Let $Y=\gHom(K,\F_2)$ and $\widehat\chi(k)=(0,\chi(k))$ for $\chi\in Y$.
The map $\chi\mapsto\epsilon F(\widehat\chi)$ is continuous and linear
over $\F_2$, by simultaneous interpolation at $\widehat\chi$,
$\widehat\psi$ and $\widehat{\chi+\psi}$. It therefore equals $\chi(c)$
for one $c\in K$, obtained by multiplying the finitely many selected
elements of $K$. Comparing $\rho$ and $\widehat{\epsilon\rho}$ in one test
shows that $\epsilon F(\rho)=\epsilon\rho(c)$ for all $\rho$.
Consequently
\[
 F_0(\rho)=\rho(c)^{-1}F(\rho)\in\ker\epsilon\cong\F_3.
\]
A common witness $k$ for $F$ becomes $c^{-1}k$ for $F_0$. Taking its
fourth power brings it into $P$ and leaves all the required values
unchanged, since fourth powers fix $\ker\epsilon$.

\subsection{One fixed sign}
Fix $\chi\in Y$. The elements $\rho\in X$ of sign $\chi$ have the form
$\rho(k)=(a(k),\chi(k))$ where
$a(kl)=a(k)+(-1)^{\chi(k)}a(l)$. These $a$ form a vector space over
$\F_3$. Their restrictions to $P$ form a subspace $W_\chi\le\F_3^P$.
Interpolation in $P$ for a pair shows that $F_0(\rho)$ depends only on
$a|_P$. Its induced map on $W_\chi$ is continuous, since restriction is a
continuous surjection from a compact space to a Hausdorff space, hence a
quotient map. Testing $a,b,a+b$ shows additivity and thus $\F_3$-linearity.
By the linear functional observation, and because $a|_P$ is a homomorphism,
some $p_\chi\in P$ satisfies $F_0(\rho)=\rho(p_\chi)$ throughout this
fiber.

\subsection{Combining the signs}
For fixed $\chi$, the compact set $\{\rho:F_0(\rho)\ne\rho(p_\chi)\}$ has closed image in
$Y$ under $\rho\mapsto\epsilon\rho$. This image misses $\chi$. Thus
$p_\chi$ works on an open cylinder about $\chi$. A finite subcover gives
a finite list of sign tests $\chi(t_1),\ldots,\chi(t_r)$ whose joint values
determine a valid choice of representative. Indeed, use all coordinates mentioned in the finitely
many cylinders. Every nonempty cell of the resulting partition lies in
a member of the cover. For an empty cell choose zero.

To combine choices $p_0,p_1$ for the two values of a test at $t$,
define an element $p$ of the $\F_3$-space $P$ by
\[
 p=\tfrac12\big(p_0+p_1+\operatorname{Ad}_t(p_0-p_1)\big),\qquad
 \operatorname{Ad}_t(x)=txt^{-1}.
\]
Indeed $\rho(\operatorname{Ad}_t x)=(-1)^{\chi(t)}\rho(x)$ in $\F_3$,
so $\rho(p)=\rho(p_{\chi(t)})$. Eliminating the tests one by one gives
a single $p\in P$ with $F_0(\rho)=\rho(p)$ for every $\rho$. Hence
$F(\rho)=\rho(cp)$, as desired. \hfill$\square$

\section{Finite witnesses against every variable bound}
\noindent
We give a direct argument in the spirit of the group constructions in
\cite{LW,SW}. For each $n\ge1$ we build a finite algebra $\alg D_n$
satisfying all identities of $\mathbf{A}$ in at most $n$ variables and failing a
specific identity of $\mathbf{A}$ in $n+1$ variables.

\subsection{The group and its letters}
Let $E=\F_2^n$ have standard basis $e_1,\ldots,e_n$ and put
$\delta=e_1+\cdots+e_n$. Take $Q=A_4$ and two noncommuting
$3$-cycles $a=(123)$ and $b=(124)$. In $Q^E$ let $y$ take values
$a,b$ at $0,\delta$, respectively, and the identity elsewhere.
Let $E$ act by translation of coordinates, so that the translate by $v$
of $y$ is supported on $\{v,v+\delta\}$. Within $Q^E\rtimes E$ put
\[
 T=\{y,e_1,\ldots,e_n\},\qquad W=\langle T\rangle.
\]
Define $\alg D_n$ on $T\times W$ by $f(x,s)=(x,xs)$ and
$d((x,s),(z,t))=(x,t)$. This uses the same signature as (1).

\subsection{Small sets of letters}
Every proper subset $T'\subset T$ generates a group embeddable in a
power of $S_3$. If $y$ is omitted, the group is elementary abelian of
exponent dividing two. Otherwise the included basis vectors span a
subspace $E'\le E$ missing $\delta$. Distinct translates of $y$ by
$E'$ have disjoint supports. They generate an elementary abelian
$3$-group $M$, and $\langle T'\rangle=M\rtimes E'$.

On the $\F_3$-space $M$ the basis vectors of $E'$ act by commuting
involutions. Successively splitting into their $+1$ and $-1$ eigenspaces
gives a common eigenbasis. On each coordinate $j$ the action is thus
by $(-1)^{\chi_j(v)}$ for some $\chi_j:E'\to\F_2$. The maps
$(m,v)\mapsto(m_j,\chi_j(v))$ into $\F_3\rtimes\F_2=S_3$ are
homomorphisms. Together with the coordinate maps on $E'$ into a
subgroup of order two, they separate points, proving the claim.

Every assignment of at most $n$ variables uses letters from a proper
subset of $T$. In (2) the two words of any valid identity of $\mathbf{A}$ agree
in $S_3$, hence also in the group generated by these letters. The state
indices agree, so the two word values multiply the same state in $W$.
This proves the asserted agreement in at most $n$ variables.

\subsection{The failed identity}
For a word $w$, set $t_{\varnothing}(z)=z$ for the empty word and
$t_{xw}(z)=f(d(x,t_w(z)))$ recursively. Then $t_w(z)$ applies the letters of $w$ to the state of $z$
by left multiplication, with the rightmost letter acting first. Put $v=x_1\cdots x_n$.
Then $\mathbf{A}$ satisfies
\[
 d\big(z,t_{z^2v z^2 v^5}(z)\big)
 \ \approx\
 d\big(z,t_{v z^2 v^5 z^2}(z)\big).
 \tag{4}
\]
Indeed $v^5$ evaluates to $v^{-1}$ in $S_3$, and a square and a
conjugate of a square both belong to the abelian subgroup $A_3$. The outer $d$ fixes the first coordinate on both sides.
In $\alg D_n$ assign $z=(y,1)$ and $x_j=(e_j,1)$. Now $v$ acts by
$\delta$, an involution. At coordinate zero the two state products
are $a^2b^2$ and $b^2a^2$, which differ because $a^2=a^{-1}$ and $b^2=b^{-1}$ do not commute. Thus (4) fails. Any finite
basis would have a finite variable bound, a contradiction. \hfill$\square$

\begingroup\footnotesize
\renewcommand{\refname}{\small\sffamily\color{ink}References}

\endgroup
\end{document}